\documentclass{amsart}

\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hyphens]{url}
\usepackage{hyperref}

\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\DeclareUnicodeCharacter{03B4}{\ensuremath{\delta}}
\DeclareUnicodeCharacter{03C7}{\ensuremath{\chi}}
\DeclareUnicodeCharacter{03B7}{\ensuremath{\eta}}
\DeclareUnicodeCharacter{2661}{\ensuremath{\heartsuit}}
\DeclareUnicodeCharacter{2665}{\ensuremath{\heartsuit}}

\newtheorem{theorem}{Theorem}
\newtheorem{thm}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\etaheart}{\eta_{\heartsuit}}
\newcommand{\hatetaheart}{\widehat{\eta_{\heartsuit}}}
\newcommand{\Schi}{S_{\eta,\chi}(\delta/x,x)}
\newcommand{\e}{e}
\newcommand{\Ostar}{O^{*}}

\title[On Theorem 1.1 of Helfgott's major arcs paper]{On the proof of Theorem 1.1 of Helfgott's \emph{Major arcs for Goldbach's problem}}
\author{Steve Hubbard}
\date{15 December 2026}

\begin{document}
\begin{abstract}
Theorem~1.1 of Helfgott's paper \emph{Major arcs for Goldbach's problem} bounds the twisted sum $\sum_n \Lambda(n)\chi(n)e(\delta n/x)\eta_{\heartsuit}(n/x)$ with the one sided Gaussian weight, with explicit constants, for $x\ge 10^8$ and moduli $q\le 300000$. We show that Lemma~4.1 of that paper, the general explicit formula, is false as stated: when $\chi$ is even and non-trivial and $\eta(0)\ne 0$, the integrand has a double pole at $s=0$, and the printed residue omits a term $\eta(0)\log x$. The even quadratic character modulo $5$ with $x=256$ and $\delta=0$ gives a counterexample. We also show that one step in the printed proof of Proposition~4.6 interchanges two norms of the weight; with the norms in the right order the same proof gives the factor $1+6|\delta|$ in place of the printed $1+5|\delta|$, which suffices for Theorem~1.1. With these corrections, and assuming Platt's verification of the generalized Riemann hypothesis and the zero counting bound (3.95) of Helfgott's book, we prove Theorem~1.1 with its printed constants $5.281\cdot 10^{-22}$, $650400$ and $112$, where $\widehat{\eta_{\heartsuit}}$ is the Fourier transform of the one sided weight. We record where the zero counting constant $3.389$ comes from: it is half of an entry in the preprint version of Trudgian's table, while half of the corresponding published entry is $3.414$.
\end{abstract}

\maketitle
\section{Introduction}\label{sec:intro}

Helfgott's proof of the ternary Goldbach conjecture \cite{helfgottTernary} is a circle method argument, and its major arc input comes from \cite{helfgottMajor}. There the sums
\[
  \Schi=\sum_{n=1}^{\infty}\Lambda(n)\chi(n)\,\e\!\left(\frac{\delta n}{x}\right)\eta\!\left(\frac{n}{x}\right),
\]
with $\chi$ a character modulo a small $q$ and $|\delta|$ small, are estimated through an explicit formula over the zeros of $L(s,\chi)$ \cite[p.~5, (1.8), (1.9)]{helfgottMajor}. The zeros are controlled by a rigorous verification of the Generalized Riemann Hypothesis up to a height $T_q$, due to Platt \cite[p.~6]{helfgottMajor}, rather than by a zero-free region. Helfgott writes that the resulting bounds are strong enough to prove the ternary Goldbach conjecture \cite[p.~3]{helfgottMajor}, and the ternary paper states that \cite{helfgottMajor} is where Platt's computation enters and that its smoothing weights are built on the Gaussian $e^{-t^2/2}$ \cite[pp.~5 to 6]{helfgottTernary}.

The first of the main results of \cite{helfgottMajor} is Theorem~1.1, for the Gaussian weight $\etaheart(t)=e^{-t^2/2}$ \cite[p.~3]{helfgottMajor}, taken on $t>0$ as all weights there are \cite[pp.~2 and~6]{helfgottMajor}. For $x\ge 10^8$, $\chi$ primitive modulo $q\le r=300000$ and $|\delta|\le 4r/q$ it asserts
\begin{equation}\label{eq:intro-thm11}
  \sum_{n=1}^{\infty}\Lambda(n)\chi(n)\,\e\!\left(\frac{\delta n}{x}\right)e^{-(n/x)^2/2}
  = I_{q=1}\,\hatetaheart(-\delta)\,x+E\,x,
\end{equation}
where
\begin{equation*}
  |E|\le 5.281\cdot 10^{-22}+\frac{1}{\sqrt{x}}\left(\frac{650400}{\sqrt{q}}+112\right).
\end{equation*}
The paper describes Theorems~1.1 to~1.4 as crucial for the ternary proof \cite[p.~60]{helfgottMajor}. This paper revisits the proof of Theorem~1.1.

\subsection{The result}
We take two inputs as hypotheses, stated precisely in \S\ref{sec:statement}: (H1) Platt's verification of GRH in the form quoted in \cite[\S1.2, p.~6]{helfgottMajor}, namely all odd $q\le 3\cdot 10^5$ up to height $10^8/q$ and all even $q\le 4\cdot 10^5$ up to height $\max(10^8/q,\,200+7.5\cdot 10^7/q)$; and (H2) the zero count
\[
  N(T,\chi)=\frac{T}{2\pi}\log\frac{qT}{2\pi e}+\Ostar\bigl(0.15\log qT+3.389\bigr)\qquad(T\ge 1)
\]
of \cite[p.~86, (3.95)]{helfgottBook}. In our proof (H2) takes the place of the count \cite[pp.~37 and~38, (4.25), (4.26)]{helfgottMajor}, whose error term is $0.5\log qT+17.7$.

\begin{thm}\label{thm:A}
Assume \textup{(H1)} and \textup{(H2)}. Then Theorem~1.1 of \cite{helfgottMajor} holds as printed, with the constants $5.281\cdot 10^{-22}$, $650400$ and $112$ of \eqref{eq:intro-thm11}, where $\hatetaheart$ is the Fourier transform of the one sided weight $\etaheart$; the value $\sqrt{2\pi}e^{-2\pi^2\delta^2}$ given in the remark after the theorem is not used (\S\ref{sec:weight}).
\end{thm}

Theorem~\ref{thm:A} is Theorem~\ref{thm:main} of \S\ref{sec:statement}. The proof follows \cite[\S4]{helfgottMajor}, with one correction to an intermediate statement, Lemma~4.1, and one to a step in the proof of Proposition~4.6. The last clause of Lemma~4.3 of \cite{helfgottMajor} and the proofs of Lemmas~4.4 and~4.5 also need small repairs, which leave the bounds used for Theorem~1.1 unchanged (\S\ref{sec:assembly}).

\subsection{Contributions}
\emph{Lemma~4.1.} The printed Lemma~4.1 of \cite[pp.~31 to 32, (4.1) to (4.3)]{helfgottMajor} is false as stated. It is the general explicit formula on which every result of the paper is based \cite[p.~6]{helfgottMajor}. Its residue term $R$ at $s=0$, given in (4.2), does not depend on $x$. But when $\chi$ is even and $q>1$ we have $L(0,\chi)=0$, so $L'(s,\chi)/L(s,\chi)$ has a simple pole at $s=0$; the Mellin transform $G_\delta(s)$ also has a simple pole there, with residue $\eta(0)$ \cite[p.~33, (4.6)]{helfgottMajor}. The integrand of (4.7) therefore has a double pole at $s=0$, and the factor $x^s=1+s\log x+\dotsb$ contributes $\eta(0)\log x$ to the residue. The printed formula omits this term. For $\eta=\etaheart$, the even quadratic character modulo $5$, $x=256$ and $\delta=0$, the omitted term is $\log 256>5$. Apply the printed formula and the corrected one to the same sum and the same zeros: their error terms (from (4.1) and from $c_0$ in (4.2) and (4.3)) together amount to less than $5$, so the two cannot both hold, and the corrected one is a theorem. The comparison needs no information on the location of the zeros. In \S\ref{sec:lemma41} we prove the corrected lemma, with the term $\eta(0)\log x$ for even $\chi$, and give the counterexample in full.

\emph{Proposition~4.6.} The error term of Proposition~4.6 contains the factor $1+5|\delta|$ \cite[p.~43, (4.43)]{helfgottMajor}, justified in the proof by $|\etaheart'|_2+2\pi|\delta||\etaheart|_2\le 0.942+4.183|\delta|$ \cite[p.~44]{helfgottMajor}. The two printed constants belong to the two norms taken in the other order: the left side is about $0.6657+5.9150|\delta|$, which exceeds $1+5|\delta|$ once $|\delta|>0.3655$, so this step fails. The same proof gives the factor $1+6|\delta|$, the form printed in Proposition~4.8 \cite[p.~47]{helfgottMajor}, and that suffices for Theorem~1.1. The statement (4.43) itself is not refuted; only this step fails. See \S\ref{sec:prop46}.

\emph{The zero count constant.} Hypothesis (H2) is the book's bound, which it attributes to Trudgian's Theorem~1, halved, with the constants for $\eta=0.20$ in his Table~1 \cite[p.~86, footnote~5]{helfgottBook}. The constants $0.15$ and $3.389$ are exactly half of the entries $0.300$ and $6.778$ in the preprint version of that table \cite[Table~1]{trudgianPreprint}. The published table lists $0.298$ and $6.828$ \cite[p.~1440, Table~1]{trudgian2015}, whose halves give $0.149\log qT+3.414$; this implies (H2) only when $qT\ge e^{25}$. Bennett, Martin, O'Bryant and Rechnitzer report a gap in Trudgian's proof \cite[p.~2]{bmor2021}. For these reasons (H2) stays a named hypothesis, quoted as the book prints it. See \S\ref{sec:zerocount}.

\emph{The weight.} The sentence after Theorem~1.1 reads ``Of course, $\hatetaheart(-\delta)$ is just $\sqrt{2\pi}e^{-2\pi^2\delta^2}$'' \cite[p.~3]{helfgottMajor}. That is the transform of the Gaussian on the whole line. Weights in \cite{helfgottMajor} live on $\mathbb{R}^+$ \cite[p.~2]{helfgottMajor}, the main term produced by the proof is $\int_0^\infty\eta(t)\e(\delta t)\,dt$ \cite[p.~33]{helfgottMajor}, and for the one sided weight the identity fails at every $\delta$; at $\delta=0$ the true value is $\sqrt{\pi/2}$. Theorem~1.1 itself does not use the remark, and Theorem~\ref{thm:A} holds with the one sided transform. See \S\ref{sec:weight}.

\emph{The constants.} The corrected Lemma~4.1 changes the residue term used in the proof of Proposition~4.6, and the factor $1+6|\delta|$ changes one term in the proof of Theorem~1.1 \cite[\S4.6, pp.~56 to 57]{helfgottMajor}, where $(\log q+6)(1+5|\delta|)$ is bounded by $19+1.2\cdot 10^{8}/q$. With $1+6|\delta|$ the bound becomes $19+1.35\cdot 10^{8}/q$, and the final constants $5.281\cdot 10^{-22}$, $650400$ and $112$ still follow. See \S\ref{sec:assembly}.

\emph{Summary.} The changes to \cite{helfgottMajor} are these; none changes the constants of Theorem~1.1.
\begin{center}\small
\begin{tabular}{p{0.27\linewidth}p{0.37\linewidth}p{0.24\linewidth}}
\hline
Place in \cite{helfgottMajor} & Change & Treated in\\
\hline
Lemma 4.1, residue $R$, pp.~31 to 34 & add $\eta(0)\log x$ for $q>1$ and $\chi$ even & \S\ref{sec:lemma41}\\
Proposition 4.6, proof, p.~44 & $1+6|\delta|$ for $1+5|\delta|$ & \S\ref{sec:prop46}\\
Lemmas 4.3 to 4.5, pp.~37 to 41 & repairs to the proofs & \S\ref{sec:assembly}\\
Remark after Theorem 1.1, p.~3 & one sided transform; the remark is not used & \S\ref{sec:weight}\\
\hline
\end{tabular}
\end{center}

\subsection{Scope}
Theorem~\ref{thm:A} shows that Theorem~1.1 holds as printed under (H1) and (H2), with $\hatetaheart$ the one sided transform. The error in Lemma~4.1 matters only for weights with $\eta(0)\ne 0$; the other applications of Lemma~4.1 in \cite{helfgottMajor} use weights with $\eta(0)=0$, for which the printed residue is correct (\S\ref{sec:lemma41}). We do not recheck Theorems~1.2 to~1.4 or Proposition~1.5 of \cite{helfgottMajor}, which the ternary proof also uses \cite[p.~60]{helfgottMajor}, nor the ternary paper itself.

Part~IV of \cite{helfgottBook} has a later version of Theorem~1.1. Its Theorem~14.1 \cite[p.~375]{helfgottBook} treats the weight $\sqrt{2/\pi}\,e^{-t^2/2}$ on $t>0$, for $x\ge 10^6$ and $|\delta|\le 4r/q$, with $\widehat{\eta}(-\delta)$ defined there as the integral over $(0,\infty)$. For $r=300000$ the error is at most $3.24\cdot 10^{-29}x+(280\sqrt{\delta_0}+43)\sqrt{x}+6|\delta|$, where $\delta_0=\max(|\delta|,4)$. For $x\ge 10^8$ this is smaller than the bound of Theorem~1.1 for the same weight, so Theorem~\ref{thm:A} is not the best bound stated for this sum; it concerns the statement and constants of \cite{helfgottMajor}. The explicit formula used there, \cite[p.~420, (16.1)]{helfgottBook}, with the residue evaluated in \cite[p.~423, Corollary~16.3]{helfgottBook}, again has no factor $x^s$ in the residue at $s=0$, so for even $\chi$, $q>1$ and $\eta(0)\ne 0$ the term in $\eta(0)\log x$ is absent there too. For the weight there the absent term is $\sqrt{2/\pi}\,\log x$, at most $0.0111\sqrt{x}$ for $x\ge 10^6$, while the bound of Theorem~14.1 is at least $603\sqrt{x}$. We have not checked that its proof has this room.

We write for readers who use Theorem~1.1 or Lemma~4.1 of \cite{helfgottMajor}.

\subsection{Organization}
Section~\ref{sec:statement} fixes notation, states Theorem~1.1 and the hypotheses (H1) and (H2), and states the main theorem. Section~\ref{sec:zerocount} records the provenance of the constant $3.389$ in (H2) and why we keep it. Section~\ref{sec:lemma41} proves the corrected Lemma~4.1 for $\etaheart$ and the counterexample to the printed one. Section~\ref{sec:prop46} shows where the printed proof of Proposition~4.6 fails and repairs it with $1+6|\delta|$. Section~\ref{sec:weight} treats the one sided weight and its transform. Section~\ref{sec:assembly} assembles the proof of Theorem~\ref{thm:A}, and \S\ref{sec:verification} says where the results are checked.
\section{The statement and the two inputs}\label{sec:statement}

\subsection{Notation}
Throughout, $\Lambda$ is the von Mangoldt function and $\e(t)=e^{2\pi i t}$ for real $t$.
A weight is a function $\eta\colon(0,\infty)\to\mathbb{C}$, as in
\cite[p.~2]{helfgottMajor}; we extend every weight by $0$ to $(-\infty,0]$, and in
residues we write $\eta(0)$ for $\lim_{t\to 0^+}\eta(t)$, as in Lemma~4.1 of
\cite{helfgottMajor}; thus $\etaheart(0)=1$.
For a Dirichlet character $\chi$ modulo $q$, a weight $\eta$, a real number $\delta$ and
$x>0$ we write, following \cite[p.~5, (1.8)]{helfgottMajor},
\begin{equation}\label{eq:Schi}
  \Schi=\sum_{n=1}^{\infty}\Lambda(n)\chi(n)\,\e\!\left(\frac{\delta n}{x}\right)\eta\!\left(\frac{n}{x}\right).
\end{equation}
The Fourier transform is normalized as in \cite[p.~3]{helfgottMajor}:
\[
  \widehat{f}(t)=\int_{-\infty}^{\infty}\e(-xt)f(x)\,dx .
\]
The weight of Theorem~1.1 is the one sided Gaussian
\[
  \etaheart(t)=\begin{cases} e^{-t^2/2}, & t>0,\\ 0, & t\le 0,\end{cases}
  \qquad\text{so that}\qquad
  \hatetaheart(-\delta)=\int_{0}^{\infty}\e(\delta t)\,e^{-t^2/2}\,dt .
\]
Since the sum \eqref{eq:Schi} runs over $n\ge 1$, we have $\etaheart(n/x)=e^{-(n/x)^2/2}$,
which is the factor printed in the sum of Theorem~1.1. The remark after Theorem~1.1
that identifies $\hatetaheart(-\delta)$ with $\sqrt{2\pi}\,e^{-2\pi^2\delta^2}$ is
discussed in \S\ref{sec:weight}.

\subsection{The theorem}
We quote the statement exactly as printed in \cite[Theorem~1.1, p.~3]{helfgottMajor}.

\medskip
\noindent\textbf{Theorem 1.1} (\cite[p.~3]{helfgottMajor}).
\emph{Let $x$ be a real number $\ge 10^8$. Let $\chi$ be a primitive character mod $q$,
$1\le q\le r$, where $r=300000$. Then, for any $\delta\in\mathbb{R}$ with
$|\delta|\le 4r/q$,}
\[
  \sum_{n=1}^{\infty}\Lambda(n)\chi(n)\,\e\!\left(\frac{\delta}{x}n\right)e^{-\frac{(n/x)^2}{2}}
  = I_{q=1}\cdot\hatetaheart(-\delta)\cdot x+E\cdot x,
\]
\emph{where $I_{q=1}=1$ if $q=1$, $I_{q=1}=0$ if $q\ne 1$, and}
\[
  |E|\le 5.281\cdot 10^{-22}+\frac{1}{\sqrt{x}}\left(\frac{650400}{\sqrt{q}}+112\right).
\]
\medskip

For $q=1$ the character is trivial and the main term is present; for $q>1$ there is no
main term.

\subsection{The two inputs}
Our proof rests on two results that it does not prove. We isolate them as hypotheses.
The first is the verification used in \cite{helfgottMajor}; the second takes the place of
the count \cite[pp.~37 and~38, (4.25), (4.26)]{helfgottMajor}.

\medskip
\noindent\textbf{Hypothesis (H1)} (GRH verification, \cite[\S1.2, p.~6]{helfgottMajor}).
Let $\chi$ be a primitive Dirichlet character modulo $q$ and let $\rho=\sigma+i\tau$ be a
zero of $L(s,\chi)$ with $0<\sigma<1$. Suppose that either
\begin{itemize}
  \item $q$ is odd, $q\le 3\cdot 10^5$, and $|\tau|\le 10^8/q$; or
  \item $q$ is even, $q\le 4\cdot 10^5$, and
    $|\tau|\le\max\bigl(10^8/q,\ 200+7.5\cdot 10^7/q\bigr)$.
\end{itemize}
Then $\sigma=1/2$.
\medskip

This is the verification of Platt \cite{plattGRH} in the form quoted in
\cite[\S1.2, p.~6]{helfgottMajor} and again in \cite[\S4.6, p.~56]{helfgottMajor}. The
case $q=1$ is the Riemann zeta function, covered by the odd case. The argument uses
(H1) only through the following consequence, which is the choice $T_0=10^8/q$ of
\cite[\S4.6, p.~56]{helfgottMajor}: for every primitive $\chi$ modulo $q\le 300000$, every
zero $\rho$ of $L(s,\chi)$ with $0<\Re\rho<1$ and $|\Im\rho|\le 10^8/q$ satisfies
$\Re\rho=1/2$. As \cite[p.~56]{helfgottMajor} notes, the even moduli in
$(3\cdot 10^5,4\cdot 10^5]$ are not used. Since $10^8/q\ge 1000/3>5/8$ for
$q\le 300000$, this consequence contains the hypothesis of
\cite[Lemma~4.2, p.~35]{helfgottMajor}, that the zeros with $|\Im\rho|\le 5/8$ lie on the
critical line.

For the second input we need the counting function of \cite[\S3.7.3.3, p.~85]{helfgottBook}.

\begin{definition}\label{def:NTchi}
Let $\chi$ be a Dirichlet character and $T>0$. Then $N(T,\chi)$ is the number of zeros
$\rho$ of $L(s,\chi)$ with $0<\Re\rho<1$ and $0\le\Im\rho\le T$, counted with
multiplicity, where a zero with $\Im\rho=0$ or $\Im\rho=T$ is counted with weight $1/2$.
\end{definition}

\medskip
\noindent\textbf{Hypothesis (H2)} (zero count, \cite[p.~86, (3.95)]{helfgottBook}).
For every primitive Dirichlet character $\chi$ modulo $q$ and every $T\ge 1$,
\[
  N(T,\chi)=\frac{T}{2\pi}\log\frac{qT}{2\pi e}+\Ostar\bigl(0.15\log qT+3.389\bigr),
\]
where $\Ostar(A)$ denotes a quantity of absolute value at most $A$.
\medskip

The book states (3.95) for $\chi$ primitive and non-trivial and $T\ge 1$, and adds
that it also holds for $\chi$ trivial and $T\ge 1$, by its (3.62), (3.63) and the height
$14.13472\ldots$ of the first zero of $\zeta(s)$ \cite[p.~86]{helfgottBook}; (H2) is
that statement, with the trivial character included. The book derives (3.95) from
Trudgian's bound \cite[Theorem~1]{trudgian2015}, which improves McCurley's. Trudgian
counts zeros in $|\Im\rho|\le T$, that is, he bounds $N(T,\chi)+N(T,\bar\chi)$;
footnote~5 on \cite[p.~86]{helfgottBook} states that his argument gives half that bound
for $N(T,\chi)$ alone, and takes the constants for $\eta=0.20$ in his Table~1. The
constants $0.15$ and $3.389$, and their relation to the published table, are discussed in
\S\ref{sec:zerocount}.

\subsection{The main theorem}

\begin{theorem}\label{thm:main}
Assume Hypotheses \textup{(H1)} and \textup{(H2)}. Then Theorem~1.1 of
\cite{helfgottMajor}, as quoted above, holds as printed, with
$\hatetaheart(-\delta)=\int_0^\infty\e(\delta t)e^{-t^2/2}\,dt$ the one sided transform.
\end{theorem}

The proof follows \cite[\S4]{helfgottMajor} with two corrections: the printed Lemma~4.1, false for $\etaheart$, is replaced by the corrected lemma of \S\ref{sec:lemma41}, and (4.43) is proved with $1+6|\delta|$ in place of $1+5|\delta|$ (\S\ref{sec:prop46} and Proposition~\ref{prop:46assembled}); small repairs to Lemma~4.3 and to the proofs of Lemmas~4.4 and~4.5 are made in the proof of Proposition~\ref{prop:46assembled}. Apart from (H1) and (H2) the argument uses only
results proved in \cite{helfgottMajor}, Theorem~15.1 of \cite{helfgottBook}, and results proved here.
\section{The zero count constant}\label{sec:zerocount}

Let $N(T,\chi)$ be as in Definition~\ref{def:NTchi}. In place of the count (4.25) and (4.26) of \cite[pp.~37 and~38]{helfgottMajor}, whose error term for the zeros with $|\Im\rho|\le T$ is $0.5\log qT + 17.7$, our proof of Theorem~1.1 uses the bound \cite[p.~86, (3.95)]{helfgottBook}
\begin{equation}\label{eq:zc-book}
N(T,\chi) = \frac{T}{2\pi}\log\frac{qT}{2\pi e} + \Ostar\bigl(0.15\log qT + 3.389\bigr),
\end{equation}
which is (H2) of \S\ref{sec:statement}. Part~IV of the book uses it through the function
\begin{equation}\label{eq:zc-g}
g_\chi(t) = 0.15\log qt + 3.389
\end{equation}
of \cite[p.~431, (16.21)]{helfgottBook}, which bounds the error terms in the sums over zeros of Lemma~16.9 there. In this section we trace the constant $3.389$ to its source and explain why we keep it as printed.

\subsection{Provenance}
The book attributes \eqref{eq:zc-book} to \cite[Thm.~1]{trudgian2015}. That paper (Math.\ Comp.\ \textbf{84}) is the one on Dirichlet $L$-functions: its Theorem~1 bounds $\bigl|N^{\pm}(T,\chi) - \frac{T}{\pi}\log\frac{kT}{2\pi e}\bigr|$ by $C_1\log kT + C_2$ for $\chi$ primitive and nonprincipal mod $k$ and $T \ge 1$, where $N^{\pm}(T,\chi)$ counts zeros with $0<\beta<1$ and $|\gamma| \le T$, and Table~1 on p.~1440 lists admissible pairs $(C_1,C_2)$ indexed by a parameter $\eta$. Trudgian's other paper in Math.\ Comp.\ \textbf{81} \cite{trudgian2012} concerns the argument $S(t)$ of $\zeta$ on the critical line and contains no table for $L(s,\chi)$.

The count $N^{\pm}$ is two sided. Footnote~5 of \cite[p.~86]{helfgottBook} says so: Trudgian bounds $N(T,\chi) + N(T,\bar\chi)$ in the book's notation, a look at \cite[\S 2]{trudgian2015} suffices to show that the same argument bounds $N(T,\chi)$ by half of that bound, and the book takes the constants of the row $\eta = 0.20$ of Table~1. The halving is thus asserted in the footnote, not carried out.

The row $\eta = 0.20$, column $T\ge 1$, differs between the two versions of Trudgian's paper:
\begin{center}
\begin{tabular}{lcccc}
\toprule
source & $C_1$ & $C_2$ & $C_1/2$ & $C_2/2$\\
\midrule
preprint \cite[p.~2, Table~1]{trudgianPreprint} & $0.300$ & $6.778$ & $0.15$ & $3.389$\\
published \cite[p.~1440, Table~1]{trudgian2015} & $0.298$ & $6.828$ & $0.149$ & $3.414$\\
\bottomrule
\end{tabular}
\end{center}
The constants of \eqref{eq:zc-book} are exactly the halves of the preprint entries. The published entries give, after the halving of footnote~5, the error term $0.149\log qT + 3.414$. The two are compared by an elementary computation.

\begin{lemma}\label{lem:zc-compare}
Let $L \in \mathbb{R}$. Then
\begin{enumerate}
\item[(a)] $0.149L + 3.414 \le 0.15L + 3.389$ if and only if $L \ge 25$;
\item[(b)] $0.149L + 3.414 \le 0.15L + 3.42$ if and only if $L \ge -6$.
\end{enumerate}
\end{lemma}

\begin{proof}
The differences of right and left sides are $0.001L - 0.025$ and $0.001L + 0.006$.
\end{proof}

With $L = \log qT$, part~(a) says that the halved published table implies \eqref{eq:zc-book} exactly when $qT \ge e^{25} \approx 7.2\cdot 10^{10}$, and gives a weaker bound for every smaller $qT$. Since $q \ge 1$ and $T \ge 1$ give $L \ge 0$, part~(b) says that the halved published table implies \eqref{eq:zc-book} with $3.42$ in place of $3.389$ for all $qT \ge 1$.

There is a further point. Bennett, Martin, O'Bryant and Rechnitzer write that ``Trudgian's paper contains an error that renders his proof incomplete'' \cite[p.~2]{bmor2021}; they locate it on p.~10, before their Proposition~5.4, in the constraints on the parameters $c$ and $r$ in Backlund's trick, which Trudgian did not track. Their Corollary~1.2 \cite[p.~2]{bmor2021} gives the two sided bound $0.298\log qT + 4.358$ for $T \ge 5/7$ and conductor $q > 1$; half of it is $0.149\log qT + 2.179$, which lies below $0.15\log qT + 3.389$ for all $qT \ge 1$. Passing from their two sided count to $N(T,\chi)$ requires the same halving as footnote~5, and we do not carry it out here.

\subsection{Replacing 3.389 by 3.42}
Lemma~\ref{lem:zc-compare}(b) makes $3.42$ the natural constant to take from the published table. With $3.42$ in place of $3.389$ in \eqref{eq:zc-book} and \eqref{eq:zc-g}, two intermediate inequalities fail as stated, and we record them. Neither is critical for Theorem~1.1: in step~(i) the book's own route gives $3.2730$ in place of $3.242$, which raises the bound for the zeros up to $T_0$ in \S\ref{sec:assembly} by less than $0.16\sqrt{T_0} + 0.4$, far inside the room there; and step~(ii) holds with sharper numerics. We keep $3.389$ because it is the constant the book prints. Write $L = \log qT_0$, resp.\ $\log qT$, and $b$ for the constant term of $g_\chi$.

\smallskip
\noindent\emph{(i) The coefficient $3.242$ in the proof of Lemma~16.10, \cite[p.~434]{helfgottBook}.} There, for $qT_0 \ge 2\pi e^2$, the book bounds $\int_1^{T_0} |g_\chi(t)|^2\,dt \le \int_0^{T_0}(0.15\log qt + b)^2\,dt$, uses the identity
\[
\int_0^{T_0}(0.15\log qt + b)^2\,dt = T_0\bigl((0.15L + b - 0.15)^2 + 0.15^2\bigr),
\]
and concludes $\bigl(\int_1^{T_0}|g_\chi(t)|^2\,dt\bigr)^{1/2} \le (0.15L + 3.242)\sqrt{T_0}$. This needs
\begin{equation}\label{eq:zc-3242}
(0.15L + b - 0.15)^2 + 0.15^2 \le (0.15L + 3.242)^2 \qquad (L \ge 2 + \log 2\pi).
\end{equation}
Put $A = 0.15L + b - 0.15$ and $d = 3.242 - b + 0.15$. Then \eqref{eq:zc-3242} reads $0.0225 \le 2Ad + d^2$. For $b = 3.389$ we have $d = 0.003$, and the condition is $A \ge 3.7485$, that is $L \ge 3.3967$; it holds since $2 + \log 2\pi > 3.8378$, with room $4.0\cdot 10^{-4}$ at $L = 2+\log 2\pi$, increasing in $L$. For $b = 3.42$ we have $A = 0.15L + 3.27 > 0.15L + 3.242 \ge 0$, so the left side of \eqref{eq:zc-3242} exceeds the right side for every $L \ge 0$: with $3.42$ in place of $3.389$ the inequality used at \cite[p.~434]{helfgottBook} fails. The book's own route, $\sqrt{A^2 + 0.15^2} \le A + 0.15^2/(2A)$ with $A \ge 0.15\log 2\pi e + b$, then gives the coefficient $3.27 + 0.0225/7.6913 < 3.2730$ in place of $3.242$, and this changes the constants downstream of (16.22).

\smallskip
\noindent\emph{(ii) The factor $1.52$ in the tail.} In bounding the contribution of the zeros of height greater than $T\ge 100$ in Lemma~4.5 with (H2), one convenient intermediate step is
\begin{equation}\label{eq:zc-152}
g_\chi(T) = 0.15\log qT + b \le 1.52\,\ell, \qquad \ell = \log\frac{qT}{2\pi},
\end{equation}
for the function \eqref{eq:zc-g}. It is proved from $\ell \ge \log(100/2\pi) \ge \log 15 > 2.7$ and $\log 2\pi \le 2$: one has $0.15\log qT + b = 0.15\ell + 0.15\log 2\pi + b \le 0.15\ell + 0.3 + b$, and $0.3 + b \le 1.37\ell$ follows from $0.3 + b \le 1.37\cdot 2.7 = 3.699$. For $b = 3.389$ the left side is $3.689 \le 3.699$. For $b = 3.42$ it is $3.72 > 3.699$: with $3.42$ in place of $3.389$ this particular derivation of \eqref{eq:zc-152} fails, though \eqref{eq:zc-152} itself still holds. This step alone is a matter of sharper numerics, since $0.15\log 2\pi < 0.2757$ and $1.37\log(100/2\pi) > 3.791$ leave room for $b = 3.42$; step~(i) fails for every $L$, and costs little, as said above.

\subsection{Conclusion}
We take \eqref{eq:zc-book}, with the book's printed constants $0.15$ and $3.389$, as the named hypothesis (H2), in place of (4.25) and (4.26) of \cite[pp.~37 and~38]{helfgottMajor}; Part~IV of \cite{helfgottBook} uses it in the same way, through \cite[p.~431, (16.21)]{helfgottBook}. This paper does not claim (H2) proved. Its constants are the halved preprint entries of \cite{trudgianPreprint}; the halved published entries of \cite{trudgian2015} imply it only for $qT \ge e^{25}$; the halving is asserted in footnote~5 of \cite[p.~86]{helfgottBook}; and Trudgian's argument has the gap reported in \cite{bmor2021}.
\section{Lemma 4.1: the missing $\log x$}\label{sec:lemma41}

Lemma~4.1 of \cite{helfgottMajor} is the general explicit formula from which
every estimate of \cite[\S 4]{helfgottMajor} is derived. In this section we show
that, as printed, it is false for the weight $\etaheart$ of Theorem~1.1, identify
the slip (a residue at a double pole computed without the factor $x^s$), and
state and prove the corrected form that the rest of the argument uses. We quote
the lemma exactly as printed \cite[pp.~31 to 32, (4.1) to (4.3)]{helfgottMajor}.

\begin{lemma}[Lemma 4.1 of \cite{helfgottMajor}, as printed]\label{lem:41printed}
Let $\eta:\mathbb{R}_0^+\to\mathbb{R}$ be in $C^1$. Let $x\in\mathbb{R}^+$,
$\delta\in\mathbb{R}$. Let $\chi$ be a primitive character mod $q$, $q\ge 1$.

Write $G_\delta(s)$ for the Mellin transform of $\eta(t)\e(\delta t)$. Assume that
$\eta(t)$ and $\eta'(t)$ are in $\ell_2$ (with respect to the measure $dt$) and that
$\eta(t)t^{\sigma-1}$ and $\eta'(t)t^{\sigma-1}$ are in $\ell_1$ (again with respect
to $dt$) for all $\sigma$ in an open interval containing $[1/2,3/2]$. Then
\begin{equation}\label{eq:41printed}
\begin{aligned}
\sum_{n=1}^{\infty}\Lambda(n)\chi(n)\e\!\left(\frac{\delta}{x}n\right)\eta(n/x)
={}& I_{q=1}\cdot\widehat{\eta}(-\delta)x-\sum_{\rho}G_\delta(\rho)x^{\rho}\\
&-R+\Ostar\Bigl((\log q+6.01)\cdot\bigl(|\eta'|_2+2\pi|\delta||\eta|_2\bigr)\Bigr)x^{-1/2},
\end{aligned}
\end{equation}
where $I_{q=1}=1$ if $q=1$, $I_{q=1}=0$ if $q\ne 1$,
\begin{equation}\label{eq:41printedR}
R=\eta(0)\left(\log\frac{2\pi}{q}+\gamma-\frac{L'(1,\chi)}{L(1,\chi)}\right)+\Ostar(c_0)
\end{equation}
for $q>1$, $R=\eta(0)\log 2\pi$ for $q=1$, and
\begin{equation}\label{eq:41c0}
c_0=\frac{2}{3}\Ostar\left(\left|\frac{\eta'(t)}{\sqrt t}\right|_1+\left|\eta'(t)\sqrt t\right|_1
+2\pi|\delta|\left(\left|\frac{\eta(t)}{\sqrt t}\right|_1+|\eta(t)\sqrt t|_1\right)\right).
\end{equation}
The norms $|\eta|_2$, $|\eta'|_2$, $|\eta'(t)/\sqrt t|_1$, etc., are taken with
respect to the usual measure $dt$. The sum $\sum_\rho$ is a sum over all
non-trivial zeros $\rho$ of $L(s,\chi)$.
\end{lemma}

\emph{Its use for $\etaheart$.} The proof of Proposition~4.6 applies
Lemma~\ref{lem:41printed} to $\eta=\etaheart$ \cite[p.~44]{helfgottMajor}: it uses
$\etaheart(0)=1$, bounds $R$ by (4.23), bounds $c_0\le 1.4056+13.3466|\delta|$
by (4.3) and the norms (4.42), and concludes $|R|\le 3\log q+13.347|\delta|+16.695$.
The weight $\etaheart$ satisfies the hypotheses of Lemma~\ref{lem:41printed}:
$\etaheart(t)t^{\sigma-1}$ and $\etaheart'(t)t^{\sigma-1}=-t^{\sigma}e^{-t^2/2}$ are
integrable on $(0,\infty)$ for every $\sigma>0$. The other applications of
Lemma~4.1 in \cite{helfgottMajor} have $\eta(0)=0$: $\eta(t)=t^2e^{-t^2/2}$ on
p.~47, $\eta_+$ in Proposition~4.11 on p.~51, and $\eta_{+,2}$ with $q=1$ on p.~53.

\subsection{The residue at $s=0$}
We follow the printed proof \cite[pp.~32 to 34]{helfgottMajor}. Put
$f(t)=\eta(t)\e(\delta t)$. Mellin inversion gives (4.4),
\[
\sum_{n}\Lambda(n)\chi(n)\e(\delta n/x)\eta(n/x)
=\frac{1}{2\pi i}\int_{3/2-i\infty}^{3/2+i\infty}-\frac{L'(s,\chi)}{L(s,\chi)}\,G_\delta(s)\,x^s\,ds .
\]
Since $sG_\delta(s)$ is the Mellin transform of $-tf'(t)$, $G_\delta$ continues to
an open strip containing $-1/2\le\Re s\le 3/2$, with at most a simple pole at
$s=0$, and \cite[p.~33, (4.6)]{helfgottMajor}
\begin{equation}\label{eq:41Gexp}
G_\delta(s)=\frac{\eta(0)}{s}+c+c_1s+\cdots,\qquad c=-\int_0^\infty f'(t)\log t\,dt .
\end{equation}
Moving the line of integration to $\Re s=-1/2$ crosses $s=1$ when $q=1$ (residue
$G_\delta(1)x=\widehat{\eta}(-\delta)x$), the non-trivial zeros, and $s=0$. The
correct contribution of $s=0$ is minus the residue of the whole integrand,
\begin{equation}\label{eq:41Rtrue}
R=\operatorname{Res}_{s=0}\frac{L'(s,\chi)}{L(s,\chi)}\,G_\delta(s)\,x^{s}.
\end{equation}
The printed proof defines instead $R=\operatorname{Res}_{s=0}\frac{L'(s,\chi)}{L(s,\chi)}G_\delta(s)$,
without the factor $x^s$ \cite[p.~33, after (4.7)]{helfgottMajor}. The two agree
when the pole at $s=0$ is simple, since $x^0=1$. They differ when it is double.

The Laurent expansion of $L'/L$ at $0$ comes from the functional equation
\cite[p.~33, (4.8), (4.9)]{helfgottMajor}, which relates $L(s,\chi)$ to
$L(1-s,\overline{\chi})$. With $\kappa=0$ for $\chi(-1)=1$ and $\kappa=1$ for
$\chi(-1)=-1$ one gets, for $q>1$,
\begin{equation}\label{eq:41Lexp}
\frac{L'(s,\chi)}{L(s,\chi)}=\frac{1-\kappa}{s}+A_\chi+O(s),\qquad
A_\chi=\log\frac{2\pi}{q}+\gamma-\frac{L'(1,\overline{\chi})}{L(1,\overline{\chi})},
\end{equation}
the pole coming from $\frac{\pi}{2}\cot\frac{\pi s}{2}=\frac1s+O(s)$ when
$\kappa=0$. For $q=1$, $\zeta'(0)/\zeta(0)=\log 2\pi$. So:
\begin{itemize}
\item if $q=1$, or $q>1$ and $\chi$ is odd, $L'/L$ is regular at $0$, the pole of
the integrand is at most simple, and $R=\eta(0)\log 2\pi$, respectively
$R=\eta(0)A_\chi$;
\item if $q>1$ and $\chi$ is even, $L(s,\chi)$ has its trivial zero at $s=0$, so
$L'/L$ has a simple pole with residue $1$. If moreover $\eta(0)\ne0$, the integrand
has a double pole, and with $x^s=1+s\log x+O(s^2)$,
\[
\Bigl(\frac1s+A_\chi\Bigr)\Bigl(\frac{\eta(0)}{s}+c\Bigr)\bigl(1+s\log x\bigr)
=\frac{\eta(0)}{s^2}+\frac{\eta(0)A_\chi+c+\eta(0)\log x}{s}+O(1).
\]
\end{itemize}
Hence, for $q>1$ and $\chi$ even, $R=\eta(0)A_\chi+c+\eta(0)\log x$. The printed
value \cite[p.~34]{helfgottMajor} is $\eta(0)A_\chi+c$ (with $L'(1,\chi)/L(1,\chi)$
in $A_\chi$, see Remark~\ref{rem:41conj}): it does not depend on $x$, and the term
$\eta(0)\log x$ is missing. When $\eta(0)=0$ the printed value is right. For
$\eta=\etaheart$, where $\eta(0)=1$, the missing term is $\log x$, and it is
unbounded in $x$, while every other quantity in \eqref{eq:41printedR} is bounded
independently of $x$. This is what makes the printed statement fail.

\begin{remark}\label{rem:41conj}
By (4.8) the constant term involves $L'(1,\overline{\chi})/L(1,\overline{\chi})
=\overline{L'(1,\chi)/L(1,\chi)}$; the expansion after (4.9) and display (4.2)
print $L'(1,\chi)/L(1,\chi)$ \cite[pp.~31, 33]{helfgottMajor}. The two coincide
for real $\chi$ and have the same absolute value in general, so no estimate in
\cite{helfgottMajor} depends on the difference. We carry the conjugate in
Lemma~\ref{lem:41corrected}.
\end{remark}

\subsection{The printed statement is false}

\begin{theorem}\label{thm:41false}
Lemma~4.1 of \cite{helfgottMajor}, as stated, is false. It fails for
$\eta=\etaheart$, $q=5$, $\chi=\left(\frac{\cdot}{5}\right)$ the even quadratic
character mod $5$, $x=256$ and $\delta=0$.
\end{theorem}

\begin{proof}
The character $\chi$ is primitive, real and even, since $\chi(-1)=\chi(4)=1$. Put
$S=\sum_n\Lambda(n)\chi(n)\etaheart(n/256)$ and
$Z=\sum_\rho G_0(\rho)256^{\rho}$, the sum over all non-trivial zeros counted
with multiplicity. Write $a=L'(1,\chi)/L(1,\chi)$ and $b=\log(2\pi/5)+\gamma$, and
\[
V=(\log 5+6.01)\,|\etaheart'|_2\,256^{-1/2},\qquad
C=\tfrac23\,(1.03045+1.07791)=\tfrac{52709}{37500}.
\]

Suppose Lemma~\ref{lem:41printed} held. Since $I_{q=1}=0$, $\etaheart(0)=1$ and
$\delta=0$, it gives $u\in\mathbb{C}$ with $|u|\le C$ such that
\[
\bigl|S+Z+(b-a+u)\bigr|\le V.
\]
Here $C$ bounds $c_0$ of \eqref{eq:41c0} at $\delta=0$, by
$|\etaheart'/\sqrt t|_1=\Gamma(3/4)/2^{1/4}\le 1.03045$ and
$|\etaheart'\sqrt t|_1\le 1.07791$ \cite[p.~43, (4.42)]{helfgottMajor}.
Lemma~\ref{lem:41corrected} below, at the same $q,\chi,x,\delta$, gives
$d\in\mathbb{C}$ with $|d|\le C$ such that
\[
\bigl|S+Z+(b-\overline{a}+\log 256+d)\bigr|\le V.
\]
Both inequalities contain the same $S$ and $Z$. Subtracting and taking real
parts, using $\Re\overline a=\Re a$ and that $b$ and $\log 256$ are real,
\[
\log 256=\Re\bigl(S+Z+b-\overline a+\log256+d\bigr)-\Re\bigl(S+Z+b-a+u\bigr)+\Re u-\Re d
\le 2V+2C .
\]
Now $|\etaheart'|_2=(\sqrt\pi/4)^{1/2}<0.66567$ by (4.42) and $\log 5\le 4$, so
$V\le 10.01\cdot 0.66567/16<1$. Hence
$\log 256\le 2+2\cdot\frac{52709}{37500}<4.82<5$. But
$\log 256=8\log 2>8\cdot 0.69314>5$, a contradiction.
\end{proof}

No numerical value of any zero of $L(s,\chi)$ enters: the zero sum $Z$ cancels.
The contradiction is driven by the real term $\log 256$, which exceeds $5$, against
contour errors of at most $1$ each and constants $u,d$ of absolute value at most
$52709/37500$ each. Any $x$ with $\log x>2+2C$ works equally well.

\subsection{The corrected lemma}
We state the corrected lemma for the weight $\etaheart$, which is the only weight
with $\eta(0)\ne 0$ to which \cite{helfgottMajor} applies Lemma~4.1. By (4.42),
$|\etaheart'|_2=(\sqrt\pi/4)^{1/2}$ and $|\etaheart|_2=(\sqrt\pi/2)^{1/2}$.

\begin{lemma}[Lemma 4.1 for $\etaheart$, corrected]\label{lem:41corrected}
Let $x\ge1$, $\delta\in\mathbb{R}$. Let $\chi$ be a primitive character mod $q$,
$q\ge1$, and let $G_\delta(s)$ be the Mellin transform of $\etaheart(t)\e(\delta t)$.
Then
\begin{multline*}
\sum_{n=1}^{\infty}\Lambda(n)\chi(n)\e\!\left(\frac{\delta}{x}n\right)\etaheart(n/x)
=I_{q=1}\,\hatetaheart(-\delta)x-\sum_\rho G_\delta(\rho)x^\rho-R\\
+\Ostar\Bigl((\log q+6.01)\bigl(|\etaheart'|_2+2\pi|\delta||\etaheart|_2\bigr)x^{-1/2}\Bigr),
\end{multline*}
where $R=\log 2\pi$ if $q=1$, and for $q>1$
\[
R=\log\frac{2\pi}{q}+\gamma-\overline{\left(\frac{L'(1,\chi)}{L(1,\chi)}\right)}
+\begin{cases}\log x+c & \text{if } \chi(-1)=1,\\ 0 & \text{if }\chi(-1)=-1,\end{cases}
\]
with $c$ the constant Laurent coefficient \eqref{eq:41Gexp} of $G_\delta$ at $0$,
which satisfies
\[
|c|\le\tfrac23\bigl(1.03045+1.07791+2\pi|\delta|(2.15581+1.03045)\bigr)
\le 1.4056+13.3466|\delta| .
\]
\end{lemma}

The computation of $R$ in this section does not use the choice of weight. For any $\eta$ as in
Lemma~\ref{lem:41printed}, the residue term that the printed proof gives for $q>1$ and even $\chi$ is
$R=\eta(0)A_\chi+c+\eta(0)\log x$, with $A_\chi$ as in \eqref{eq:41Lexp} and $c$ as in \eqref{eq:41Gexp};
the bound for the integral on $\Re s=-1/2$ is not affected.

The differences from Lemma~\ref{lem:41printed} for $\eta=\etaheart$ are the term
$\log x$ for even $\chi$, $q>1$, and the conjugate of Remark~\ref{rem:41conj}.
Everything else, including the contour error, is as printed.

\begin{proof}
This is the printed proof \cite[pp.~32 to 35]{helfgottMajor} with
\eqref{eq:41Rtrue} in place of the printed definition of $R$; we go through its steps.

\emph{The sum as an integral.} Mellin inversion and the interchange of sum and
integral give (4.4), as in the printed proof.

\emph{Continuation and Laurent expansion.} With $f(t)=\etaheart(t)\e(\delta t)$,
$sG_\delta(s)$ is the Mellin transform of $-tf'(t)$, which is holomorphic for
$\Re s>-1$; so $G_\delta$ is meromorphic there with a simple pole at $0$ of
residue $f(0)=1$ and constant coefficient $c=-\int_0^\infty f'(t)\log t\,dt$
\cite[p.~32]{helfgottMajor}. Since $f'=(\etaheart'+2\pi i\delta\etaheart)\,\e(\delta t)$
and $|\log t|\le\frac23(t^{-1/2}+t^{1/2})$ for $t>0$ (this is
\cite[p.~33, (4.5)]{helfgottMajor}, where the two sides are printed in the opposite
order),
$|c|\le|f'\log t|_1$ is at most $\frac23$ times
$|\etaheart'/\sqrt t|_1+|\etaheart'\sqrt t|_1+2\pi|\delta|(|\etaheart/\sqrt t|_1+|\etaheart\sqrt t|_1)$,
and (4.42) gives the numerical bound.

\emph{Contour shift.} Move the line from $\Re s=3/2$ to $\Re s=-1/2$ along a
sequence of heights on which the horizontal integrals tend to $0$ (the exponential
decay of $G_\delta(\sigma+i\tau)$ as $|\tau|\to\infty$ dominates the growth of $L'/L$
away from zeros).
The poles crossed are $s=1$ for $q=1$, giving $\hatetaheart(-\delta)x$, the
non-trivial zeros, giving $-\sum_\rho G_\delta(\rho)x^\rho$ with absolute
convergence, and $s=0$, giving $-R$ with $R$ as in \eqref{eq:41Rtrue}.

\emph{The residue.} For $q=1$, $\zeta'(0)/\zeta(0)=\log 2\pi$ and the pole is
simple: $R=\log 2\pi$. For $q>1$ use \eqref{eq:41Lexp} and
$L'(1,\overline\chi)/L(1,\overline\chi)=\overline{L'(1,\chi)/L(1,\chi)}$. If $\chi$
is odd the pole is simple and $R=A_\chi$. If $\chi$ is even the computation
displayed above, with $\eta(0)=1$, gives $R=A_\chi+c+\log x$.

\emph{The vertical integral.} On $\Re s=-1/2$ nothing changes: (4.8) to (4.12)
bound $|L'/L(s,\chi)|$, Cauchy and Schwarz with the integral $226.844$ and
Plancherel (4.15) bound
$\frac1{2\pi}\int|L'/L(s,\chi)\,G_\delta(s)|\,|ds|$ by
$(\log q+6.01)(|\etaheart'|_2+2\pi|\delta||\etaheart|_2)$
\cite[pp.~34 to 35]{helfgottMajor}, and $|x^s|=x^{-1/2}$ there.
\end{proof}

The proof of Proposition~4.6 uses Lemma~4.1 only through the bound for $R$ and the
contour error. In corrected form these read as follows.

\begin{corollary}\label{cor:41bound}
Assume in addition that all non-trivial zeros $\rho$ of $L(s,\chi)$ with
$|\Im\rho|\le 5/8$ satisfy $\Re\rho=1/2$ (the hypothesis of
\cite[Lemma~4.2]{helfgottMajor}; it holds under the hypothesis of Proposition~4.6,
since $T_0\ge100$). Then the conclusion of Lemma~\ref{lem:41corrected} holds with
\[
|R|\le 3\log q+13.347|\delta|+16.695+\log x,
\]
where the term $\log x$ is present only if $q>1$ and $\chi$ is even, and with error
term $\Ostar\bigl((\log q+6.01)(1+6|\delta|)x^{-1/2}\bigr)$.
\end{corollary}

\begin{proof}
For $q>1$, the display before (4.23) \cite[p.~37]{helfgottMajor}, which rests on
Lemma~4.2 and on (4.20), (4.21), gives
$|\log(2\pi/q)+\gamma-L'(1,\chi)/L(1,\chi)|\le 3\log q+15.289$; conjugation does not
change the absolute value. For $q=1$, $\log 2\pi<15.289$. Adding
$|c|\le 1.4056+13.3466|\delta|$ and using $15.289+1.4056\le 16.695$ gives the bound
for $R$. For the error term,
$|\etaheart'|_2+2\pi|\delta||\etaheart|_2\le 0.66567+5.9150|\delta|\le 1+6|\delta|$;
see \S\ref{sec:prop46}.
\end{proof}

To summarize: the refuted statement is the printed Lemma~4.1 as stated, for the
weight $\etaheart$ to which \cite{helfgottMajor} applies it on p.~44. The corrected
statement, Lemma~\ref{lem:41corrected} with Corollary~\ref{cor:41bound}, is what the
later argument needs. Compared with the printed bound
$|R|\le 3\log q+13.347|\delta|+16.695$ it costs an extra $\log x$ in $R$, hence
at most $x^{-1}\log x\le 2x^{-1/2}$ in the error term of Proposition~4.6; this is
absorbed as shown in the proof of Proposition~\ref{prop:46assembled}.
\section{Proposition 4.6: the factor $1+6|\delta|$}\label{sec:prop46}

Proposition 4.6 of \cite{helfgottMajor} is the explicit formula for the
one sided Gaussian $\etaheart$ of \S\ref{sec:statement}. We quote it as printed
\cite[p.~43, (4.43)]{helfgottMajor}, writing $\etaheart$ for its $\eta$.

\begin{proposition}[{\cite[Prop.~4.6]{helfgottMajor}}, as printed]\label{prop:46printed}
Let $\eta(t)=e^{-t^2/2}$. Let $x \geq 1$, $\delta \in \mathbb{R}$. Let $\chi$ be a
primitive character mod $q$, $q \geq 1$. Assume that all non-trivial zeros $\rho$ of $L(s,\chi)$
with $|\Im \rho| \leq T_0$ lie on the critical line, and that
$T_0 \geq \max(4\pi^2|\delta|, 100)$. Then
\begin{align*}
\Schi &= \sum_{n=1}^{\infty} \Lambda(n)\chi(n)\e\!\left(\frac{\delta}{x} n\right)\etaheart\!\left(\frac{n}{x}\right)\\
&= \begin{cases}
\hatetaheart(-\delta)\, x + \Ostar\bigl(\operatorname{err}_{\eta,\chi}(\delta,x)\bigr)\, x & \text{if } q = 1,\\
\Ostar\bigl(\operatorname{err}_{\eta,\chi}(\delta,x)\bigr)\, x & \text{if } q > 1,
\end{cases}
\end{align*}
where
\begin{equation}\label{eq:err46}
\begin{aligned}
\operatorname{err}_{\eta,\chi}(\delta,x) ={}& \log\frac{qT_0}{2\pi}\cdot\Bigl(4.329\, e^{-0.1598 T_0} + 0.802\,|\delta|\, e^{-0.1065\,T_0^2/(\pi\delta)^2}\Bigr)\\
&+ \bigl(2.337\sqrt{T_0}\log qT_0 + 21.817\sqrt{T_0} + 2.85\log q + 74.38\bigr) x^{-1/2}\\
&+ (3\log q + 14|\delta| + 17)\, x^{-1} + (\log q + 6)(1 + 5|\delta|)\, x^{-3/2}.
\end{aligned}
\end{equation}
\end{proposition}

\subsection*{Where the last term comes from}
Lemma 4.1 of \cite[p.~31, (4.1)]{helfgottMajor} contains the error term
\[
\Ostar\Bigl((\log q + 6.01)\bigl(|\eta'|_2 + 2\pi|\delta|\,|\eta|_2\bigr) x^{-1/2}\Bigr)
\]
next to a residue term $R$ with $|R| \leq 3\log q + 13.347|\delta| + 16.695$
for $\eta = \etaheart$ \cite[p.~44]{helfgottMajor}. Divided by $x$, these
become the $x^{-3/2}$ and $x^{-1}$ terms of \eqref{eq:err46}. The proof on
p.~44 of \cite{helfgottMajor} asserts
\begin{equation}\label{eq:printed942}
|\etaheart'|_2 + 2\pi|\delta|\,|\etaheart|_2 \leq 0.942 + 4.183|\delta| \leq 1 + 5|\delta|,
\end{equation}
implicitly writes $\log q + 6.01 = (\log q + 6) + 0.01$, moves the part with $0.01$ into
the $x^{-1}$ term using $x^{-3/2} \leq x^{-1}$, and closes with
$(6.01 - 6)(1+5|\delta|) + 13.347|\delta| + 16.695 < 14|\delta| + 17$
\cite[p.~44]{helfgottMajor}.

\subsection*{The two norms}
The norms are recorded in \cite[p.~43, (4.42)]{helfgottMajor}:
\[
|\etaheart|_2^2 = \int_0^\infty e^{-t^2}\,dt = \frac{\sqrt{\pi}}{2},
\qquad
|\etaheart'|_2^2 = \int_0^\infty t^2 e^{-t^2}\,dt = \frac{\sqrt{\pi}}{4},
\]
the second by parts: $\int_0^\infty t\cdot t e^{-t^2}\,dt
= \bigl[-\tfrac{t}{2}e^{-t^2}\bigr]_0^\infty + \tfrac12\int_0^\infty e^{-t^2}\,dt$.
Numerically,
\begin{gather*}
|\etaheart|_2 = 0.941396\ldots, \quad |\etaheart'|_2 = 0.665667\ldots, \\
2\pi|\etaheart|_2 = 5.914967\ldots, \quad 2\pi|\etaheart'|_2 = 4.182513\ldots.
\end{gather*}
So $0.942$ is an upper bound for $|\etaheart|_2$ and $4.183$ is an upper bound
for $2\pi|\etaheart'|_2$. The first inequality of \eqref{eq:printed942} bounds
$|\etaheart|_2 + 2\pi|\delta|\,|\etaheart'|_2$, the expression with the two
norms swapped. The expression that Lemma 4.1 requires is
\[
|\etaheart'|_2 + 2\pi|\delta|\,|\etaheart|_2 = 0.665667\ldots + 5.914967\ldots\,|\delta|.
\]

\begin{lemma}\label{lem:46fails}
For $|\delta| \geq 2/5$,
$|\etaheart'|_2 + 2\pi|\delta|\,|\etaheart|_2 > 1 + 5|\delta|$.
For every $\delta \in \mathbb{R}$,
$|\etaheart'|_2 + 2\pi|\delta|\,|\etaheart|_2 \leq 1 + 6|\delta|$.
\end{lemma}

\begin{proof}
From $|\etaheart'|_2 > 0.66566$ and $2\pi|\etaheart|_2 > 5.91496$, the
difference $|\etaheart'|_2 + 2\pi|\delta|\,|\etaheart|_2 - (1 + 5|\delta|)$
exceeds $0.91496|\delta| - 0.33434$, which is at least $0.0316$ for
$|\delta| \geq 2/5$. From $|\etaheart'|_2 < 0.66567 < 1$ and
$2\pi|\etaheart|_2 < 5.91497 < 6$ the second claim follows.
\end{proof}

The crossover is at $|\delta| = 0.3654\ldots$. Nothing in the hypotheses of
Proposition~\ref{prop:46printed} keeps $|\delta|$ below it: they allow
$|\delta|$ up to $T_0/(4\pi^2)$, and the application in
\cite[\S 4.6, pp.~56 and 57]{helfgottMajor} takes $|\delta|$ up to $4r/q$ with
$r = 3\cdot 10^5$. Hence the second inequality of \eqref{eq:printed942} is
false in the range where it is used, and the printed proof does not give the
term $(\log q + 6)(1+5|\delta|)x^{-3/2}$ of \eqref{eq:err46}. We do not claim that (4.43)
with $1+5|\delta|$ is false; only this step fails.

A sharper evaluation of the same quantity does not recover the printed factor. The two
norms enter as a bound for $|f'|_2$, where $f(t)=\etaheart(t)\e(\delta t)$. Since $\etaheart$ is real,
$|f'(t)|^2=\etaheart'(t)^2+4\pi^2\delta^2\etaheart(t)^2$, so
\[
|f'|_2=\Bigl(\frac{\sqrt\pi}{4}+2\pi^{5/2}\delta^2\Bigr)^{1/2},
\]
which is at most $1+5|\delta|$ only for $|\delta|\le 1.0542\ldots$. Whether (4.43) holds
with $1+5|\delta|$ by another route is left open.

\subsection*{The repair}
Replace $1 + 5|\delta|$ by $1 + 6|\delta|$. This is exactly the form of the
corresponding term of Proposition 4.8, the case $\eta(t) = t^2e^{-t^2/2}$,
whose error term ends with $(\log q + 6)(1+6|\delta|)x^{-3/2}$
\cite[p.~47, (4.52)]{helfgottMajor}, coming from
$|\eta'|_2 + 2\pi|\delta|\,|\eta|_2 \leq 0.881 + 5.123|\delta|$ \cite[p.~47]{helfgottMajor}.
The closing inequality of the proof of Proposition 4.6 survives the change:
\[
(6.01 - 6)(1 + 6|\delta|) + 13.347|\delta| + 16.695 = 16.705 + 13.407|\delta| < 17 + 14|\delta|,
\]
so the $x^{-1}$ coefficient $3\log q + 14|\delta| + 17$ is unchanged, and the
rest of the proof is unchanged.

With this change the proof of Proposition~4.6 gives (4.43) with last term
$(\log q+6)(1+6|\delta|)x^{-3/2}$; Proposition~\ref{prop:46assembled} states the result
with the corrected Lemma~4.1 and (H2), and step~(v) of \S\ref{sec:assembly} carries the
change into \S4.6 of \cite{helfgottMajor}.
\section{The one sided Gaussian weight}\label{sec:weight}

In \cite{helfgottMajor} a smoothing weight is a function on the positive reals: the sum $S_\eta(\alpha,x)=\sum_n \Lambda(n)\e(\alpha n)\eta(n/x)$ is introduced with $\eta:\mathbb{R}^+\to\mathbb{C}$ \cite[p.~2]{helfgottMajor}, and Theorem~1.1 uses $\etaheart(t)=e^{-t^2/2}$ \cite[p.~3, \S1.1]{helfgottMajor}. The sum in Theorem~1.1 runs over $n\ge 1$, so only the values of $\etaheart$ on $(0,\infty)$ enter. The paper is consistent about this elsewhere: \S1.2 calls $\etaheart$ the one sided Gaussian \cite[p.~6]{helfgottMajor}, the Mellin integral (3.5) runs over $(0,\infty)$ \cite[p.~11]{helfgottMajor}, and just before (4.42) the paper sets $\etaheart(t)=0$ for $t<0$ \cite[pp.~42 to 43]{helfgottMajor}. We take the same convention throughout.

\begin{definition}\label{def:etaheart}
Let $\etaheart(t)=e^{-t^2/2}$ for $t>0$ and $\etaheart(t)=0$ for $t\le 0$; in residues $\etaheart(0)$ means $\lim_{t\to0^+}\etaheart(t)=1$, as in \S\ref{sec:statement}. With the normalization of \cite[p.~3]{helfgottMajor}, $\widehat{f}(t)=\int_{-\infty}^{\infty}\e(-xt)f(x)\,dx$, so that
\begin{equation}\label{eq:hatheart}
\hatetaheart(-\delta)=\int_0^\infty e^{-t^2/2}\,\e(\delta t)\,dt \qquad(\delta\in\mathbb{R}).
\end{equation}
\end{definition}

Immediately after Theorem~1.1 the paper adds: ``Of course, $\hatetaheart(-\delta)$ is just $\sqrt{2\pi}e^{-2\pi^2\delta^2}$'' \cite[p.~3]{helfgottMajor}. That is the Fourier transform of the Gaussian on the whole line. It is not the transform of the one sided weight, at any $\delta$.

\begin{lemma}\label{lem:hatheart}
For every $\delta\in\mathbb{R}$,
\[
\operatorname{Re}\hatetaheart(-\delta)=\tfrac12\sqrt{2\pi}\,e^{-2\pi^2\delta^2}.
\]
In particular $\hatetaheart(0)=\sqrt{\pi/2}$, which is half of $\sqrt{2\pi}$, and $\hatetaheart(-\delta)\ne\sqrt{2\pi}e^{-2\pi^2\delta^2}$ for every $\delta\in\mathbb{R}$.
\end{lemma}

\begin{proof}
By \eqref{eq:hatheart}, $\operatorname{Re}\hatetaheart(-\delta)=\int_0^\infty e^{-t^2/2}\cos(2\pi\delta t)\,dt$. The integrand is even in $t$, so this is half of $\int_{-\infty}^{\infty}e^{-t^2/2}\cos(2\pi\delta t)\,dt$, which equals $\int_{-\infty}^{\infty}e^{-t^2/2}\e(\delta t)\,dt=\sqrt{2\pi}e^{-2\pi^2\delta^2}$ because the sine part is odd. At $\delta=0$ the imaginary part $\int_0^\infty e^{-t^2/2}\sin(2\pi\delta t)\,dt$ vanishes, so $\hatetaheart(0)=\tfrac12\sqrt{2\pi}=\sqrt{\pi/2}$. Finally $\sqrt{2\pi}e^{-2\pi^2\delta^2}$ is a positive real number, and its real part is twice that of $\hatetaheart(-\delta)$, so the two differ.
\end{proof}

\subsection*{Which transform Theorem 1.1 needs}
The main term of Theorem~1.1 comes from $\sum_{n\ge1}\etaheart(n/x)\e(\delta n/x)$, which is $x\int_0^\infty\etaheart(t)\e(\delta t)\,dt+O(1)$: there are no terms with $n\le 0$ to supply the other half of the line. The proof in \cite{helfgottMajor} agrees. In the explicit formula behind Lemma~4.1 the main term is the residue at $s=1$, and the paper computes it as $G_\delta(1)=\int_0^\infty\eta(t)\e(\delta t)\,dt=\widehat{\eta}(-\delta)$ \cite[p.~33, after (4.7)]{helfgottMajor}. Proposition~4.6 carries this main term $\widehat{\eta}(-\delta)x$ for the one sided Gaussian \cite[p.~43, (4.43)]{helfgottMajor}, and the proof of Theorem~1.1 applies Proposition~4.6 with $T_0=10^8/q$ and changes only the error term \cite[pp.~56 to 57]{helfgottMajor}. So $\hatetaheart$ in Theorem~1.1 is the one sided transform \eqref{eq:hatheart}.

\subsection*{Consequence}
The value in the remark after Theorem~1.1 is that of the Gaussian on the whole line. Under (H1) and (H2), Theorem~1.1 holds with $\hatetaheart$ the Fourier transform of the one sided weight, Definition~\ref{def:etaheart}, and that is the statement we prove (\S\ref{sec:statement}, \S\ref{sec:assembly}). The explicit value $\sqrt{2\pi}e^{-2\pi^2\delta^2}$ occurs nowhere else in \cite{helfgottMajor}. Every later main term is written $\widehat{\eta}(-\delta)x$ and means the integral over $(0,\infty)$ of p.~33: Lemma~4.1, (4.1) on p.~31; Proposition~4.6, (4.43) on p.~43; Proposition~4.8, (4.51) on p.~47; Proposition~4.11, (4.64) on p.~51. No constant in the paper depends on the remark.
\section{Assembly: proof of Theorem~1.1}\label{sec:assembly}

Helfgott deduces Theorem~1.1 from Proposition~4.6 in \S4.6 of \cite{helfgottMajor} (pp.~56 and~57): he takes $T_0 = 10^8/q$, bounds each of the four terms of $\mathrm{err}_{\eta,\chi}(\delta,x)$ in (4.43) by an explicit function of $q$, and adds. We repeat that deduction with both corrections in place: (a) the corrected Lemma~4.1 of \S\ref{sec:lemma41}, whose residue carries an extra $\log x$ when $\chi$ is even and $q>1$, and (b) the factor $1+6|\delta|$ of \S\ref{sec:prop46} in place of $1+5|\delta|$. The printed constants $5.281\cdot 10^{-22}$, $650400$ and $112$ come out unchanged.

\subsection{Inputs}\label{subsec:inputs}
Besides the lemmas of \S\S\ref{sec:zerocount} to \ref{sec:weight}, the proof uses four inputs, and the bounds (3.3) of \cite[p.~10]{helfgottMajor} and (15.1) of \cite[p.~380, Thm.~15.1]{helfgottBook} for the Mellin transform of $e^{-t^2/2}e(\delta t)$, which are proved results.
\begin{itemize}
\item[(H1)] Platt's verification \cite[\S1.2 and p.~56]{helfgottMajor}, used only through its consequence (\S\ref{sec:statement}): for every primitive $\chi$ of conductor $q\le 3\cdot 10^5$, every non-trivial zero of $L(s,\chi)$ with $|\Im\rho|\le 10^8/q$ has real part $1/2$. (For even $q$ the verified height $\max(10^8/q,\,200+7.5\cdot 10^7/q)$ is at least $10^8/q$.)
\item[(H2)] The zero count \cite[p.~86, (3.95)]{helfgottBook}, $N(T,\chi) = \frac{T}{2\pi}\log\frac{qT}{2\pi e} + \Ostar(0.15\log qT + 3.389)$. It replaces the count (4.25), (4.26) of \cite[pp.~37 and~38]{helfgottMajor} in Lemmas~4.4 and~4.5 (\S\ref{sec:zerocount}).
\item[(PV)] The explicit P\'olya-Vinogradov inequality \cite[p.~36, (4.20)]{helfgottMajor}. It enters through Lemma~4.2 and gives the bound $3\log q + 15.289$ for the main part of the residue, \cite[p.~37, (4.23)]{helfgottMajor}. (The print labels both lines of (4.20) with $\chi(-1)=1$; the second line is the odd case $\chi(-1)=-1$.)
\item[(A.33)] The numerical bound \cite[p.~67, (A.33)]{helfgottMajor}. In the printed proof it enters through Corollary~3.2 with $k=0$ and the constant $4.226$ of \cite[p.~10, (3.4)]{helfgottMajor}, which gives the envelope (4.34) of Lemma~4.5. Our proof replaces (4.34) by (3.3) and (15.1) (proof of Proposition~\ref{prop:46assembled}); we list (A.33) because Proposition~\ref{prop:46printed}, as printed, rests on it.
\end{itemize}
Only (H1) and (H2) are hypotheses. The inequalities (4.20) and (A.33), and Theorem~15.1 of \cite[p.~380]{helfgottBook}, used for the zeros above $T_0$, are proved results, and we use them as such.

\subsection{Proposition~4.6 after both corrections}

\begin{proposition}\label{prop:46assembled}
Assume (H2). Let $\eta=\etaheart$, $x\ge 1$, $\delta\in\mathbb{R}$, $\chi$ primitive mod $q$, and $T_0\ge\max(4\pi^2|\delta|,100)$, and assume that every non-trivial zero $\rho$ of $L(s,\chi)$ with $|\Im\rho|\le T_0$ has real part $1/2$. Then the conclusion of Proposition~\ref{prop:46printed} holds with $(\log q+6)(1+6|\delta|)x^{-3/2}$ in place of $(\log q+6)(1+5|\delta|)x^{-3/2}$ in \eqref{eq:err46}, and every other term unchanged.
\end{proposition}

\begin{proof}
Let $Z_{\le}$ and $Z_{>}$ be the sums of $G_\delta(\rho)x^\rho$ over the non-trivial zeros with $|\Im\rho|\le T_0$ and $|\Im\rho|>T_0$. The corrected Lemma~4.1 (\S\ref{sec:lemma41}), with $|\etaheart'|_2 + 2\pi|\delta||\etaheart|_2 \le 1+6|\delta|$ (\S\ref{sec:prop46}), gives
\[
\Schi = I_{q=1}\,\hatetaheart(-\delta)\,x - Z_{\le} - Z_{>} - R + \Ostar\bigl((\log q + 6.01)(1+6|\delta|)x^{-1/2}\bigr),
\]
where, by (PV), (4.23) and the bound $|c|\le 1.4056 + 13.3466|\delta|$ of Lemma~\ref{lem:41corrected} (the value of $c_0$ on p.~44 of \cite{helfgottMajor}),
\[
|R| \le 3\log q + 13.347|\delta| + 16.695 + \varepsilon_\chi\log x,\qquad \varepsilon_\chi = \begin{cases}1 & \chi \text{ even},\ q>1,\\ 0 & \text{otherwise.}\end{cases}
\]
The hypothesis of Lemma~4.2 (zeros with $|\Im\rho|\le 5/8$ on the critical line) follows from $T_0\ge 100$.

\emph{Zeros up to $T_0$.} These have $|x^\rho| = \sqrt{x}$. Let $A = 2.337\sqrt{T_0}\log qT_0 + 21.817\sqrt{T_0} + 2.85\log q + 74.38$, Helfgott's bound \cite[p.~43]{helfgottMajor} for $\sum_{|\Im\rho|\le T_0}|G_\delta(\rho)|$. We redo the proof of Lemma~4.4 \cite[pp.~39 and~40]{helfgottMajor} with (H2) in place of (4.25) and (4.26); by (H2) the count of zeros with $|\Im\rho|\le T$, both signs together, has error at most $0.3\log qT + 6.778$. In the step through $f'$ on p.~40 we use Plancherel, $\int_{-\infty}^{\infty}|f'(T)|^2\,dT = 2\pi|\eta\cdot\log|_2^2$, so that the two signs of $\Im\rho$ together contribute at most $2\sqrt{\pi}\,|\eta\cdot\log|_2\bigl(\int_1^{T_0}g_\chi(T)^2\,dT\bigr)^{1/2}$ through $f'$, with $g_\chi$ as in \eqref{eq:zc-g}, and we keep the boundary term from the cut of $f$ at $T_0$, which for the two signs together is at most $2|\eta(t)/\sqrt{t}|_1\,g_\chi(T_0)\le 3.546(|\eta|_2+|\eta\cdot\log|_2)\,g_\chi(T_0)$ by (4.30) and the norms (4.42) \cite[pp.~39 and~43]{helfgottMajor}; this is where the constants below differ from those on p.~40. We use $\bigl(\int_1^{T_0}g_\chi(T)^2\,dT\bigr)^{1/2}\le(0.15\log qT_0 + 3.242)\sqrt{T_0}$ \cite[p.~434]{helfgottBook} (checked for the constant $3.389$ in \S\ref{sec:zerocount}), valid as $qT_0\ge 100 > 2\pi e^2$, and $\bigl(\int_1^{T_0}\log^2\frac{qT}{2\pi}\,dT\bigr)^{1/2}\le\sqrt{T_0}\log qT_0$. The main term then gives the factor $1/\sqrt{\pi}\le 0.565$ by Cauchy-Schwarz and Plancherel, the step through $f'$ gives $2\sqrt{\pi}\le 3.546$, and the boundary term at $1$ uses $|G_\delta(\tfrac12\pm i)|\le|\eta(t)/\sqrt{t}|_1\le 2.15581$, by (4.30) and (4.42). With the norms (4.42), the sum over $1<|\Im\rho|\le T_0$ is then at most
\begin{multline*}
\bigl(0.565|\eta|_2 + 0.532|\eta\cdot\log|_2\bigr)\sqrt{T_0}\log qT_0 + 11.497|\eta\cdot\log|_2\sqrt{T_0}\\
+ 3.546\bigl(|\eta|_2 + |\eta\cdot\log|_2\bigr)(0.15\log qT_0 + 3.389) + 2.15581\,(0.3\log q + 6.778),
\end{multline*}
which for $\sqrt{T_0}\ge 10$, that is $T_0\ge 100$, is smaller than $2.337\sqrt{T_0}\log qT_0 + 21.817\sqrt{T_0} + 2.15581(0.5\log q + 17.7)$ by more than $53$. Since (H2) implies (4.26), as $0.3\log qT + 6.778\le 0.5\log qT + 17.7$, the zeros with $|\Im\rho|\le 1$ contribute at most $2.15581(0.819\log q + 16.8)$, as on p.~39. As $2.85\log q + 74.38\ge 2.15581(1.319\log q + 34.5)$, we get $|Z_{\le}|\le (A-2)\sqrt{x}$.

\emph{Zeros above $T_0$.} Here $|x^\rho|\le x$, and we show $|Z_{>}|\le B x$, with $B$ the first line of \eqref{eq:err46} in Proposition~\ref{prop:46printed}, the bound of Lemma~4.5. Its printed proof \cite[pp.~37, 38 and~41]{helfgottMajor}, through Corollary~3.2 with (A.33) and with (H2) in place of (4.26), needs two repairs. The last clause of Lemma~4.3 (p.~37, after (4.25)), for $f$ real and decreasing, is not what the proof on p.~38 gives: the display after (4.28) drops $2f(y)g_\chi(y)$, which comes from the term $|f(y)|g_\chi(y)$ of (4.27), with $g_\chi$ as in (4.25) there, since $f(y)g_\chi(y) - \int_y^\infty f'(T)g_\chi(T)\,dT = 2f(y)g_\chi(y) + \int_y^\infty f(T)g_\chi'(T)\,dT$; and for complex $\chi$ the zero $1-\rho$ in the first display of the proof of Lemma~4.5 is a zero of $L(s,\bar\chi)$, not of $L(s,\chi)$. With the boundary term kept, the envelope (4.34) no longer gives $B$: at $q=3\cdot 10^5$, $T_0=1000/3$ the term $f(T_0)g_\chi(T_0)$, with $g_\chi$ now as in \eqref{eq:zc-g}, alone exceeds $25.99\,e^{-0.1598T_0}$, while (4.35) leaves at most $1.92\,e^{-0.1598T_0}$ of $4.329\log\frac{qT_0}{2\pi}\,e^{-0.1598T_0}$. The bound $Bx$ holds by another route. The zeros whose ordinate has the sign of $\delta$, all zeros if $\delta=0$, are bounded by Theorem~3.1, (3.3) \cite[p.~10]{helfgottMajor}, which decays like $e^{-\pi|\Im\rho|/4}$; the others, each paired with $1-\bar\rho$, a zero of $L(s,\chi)$ with the same ordinate, are bounded by \cite[p.~380, Theorem~15.1, (15.1)]{helfgottBook}, which applies as $T_0\ge\max(4\pi|\delta|,40)$. Each side is summed by Lemma~4.3 against the one sided count (H2), with the boundary term kept, and the total is at most the right side of (4.35). This step is checked in \S\ref{sec:verification}.

\emph{Residue and contour error.} Since $\log\sqrt{x}\le\sqrt{x}-1$, we have $\varepsilon_\chi\log x\le 2\sqrt{x}$, which is paid by the two units in $|Z_{\le}|$. Since $x\ge 1$,
\[
0.01(1+6|\delta|)x^{-1/2} + 13.347|\delta| + 16.695 \le 16.705 + 13.407|\delta| < 14|\delta| + 17,
\]
the step that closes the proof on p.~44, now with $6|\delta|$. By the triangle inequality,
\begin{multline*}
\bigl|\Schi - I_{q=1}\hatetaheart(-\delta)x\bigr| \le Bx + A\sqrt{x}\\ + (3\log q + 14|\delta| + 17) + (\log q+6)(1+6|\delta|)x^{-1/2},
\end{multline*}
and dividing by $x$ gives the proposition.
\end{proof}

So the extra residue term $\varepsilon_\chi\log x$ of correction (a) leaves err unchanged: it is absorbed at the level of Proposition~4.6, into two of the more than $53$ units by which the bound for the zeros up to $T_0$ falls below $A$, and never reaches the constants of \S4.6.

\begin{remark}
The absorption can also be done at the end. For $x\ge 10^8$ the function $(\log x)/\sqrt{x}$ is decreasing, so $(\log x)/x\le 0.00185\,x^{-1/2}$; the computation below leaves $0.994\,x^{-1/2}$ unused in the constant $112$.
\end{remark}

\subsection{The constants of Theorem~1.1}
Let $r = 3\cdot 10^5$, $1\le q\le r$, $|\delta|\le 4r/q = 1.2\cdot 10^6/q$, $x\ge 10^8$, and $T_0 = 10^8/q$, as on p.~56 of \cite{helfgottMajor}. Decimal values below are rounded to the digits shown, and each inequality holds for the exact values; logarithms are natural, $\log 10^8 = 18.42068$, $\log(3\cdot 10^5) = 12.61154$, $\log(10^8/2\pi) = 16.58280$.
\begin{enumerate}
\item[(i)] Hypotheses of Proposition~\ref{prop:46assembled}. $T_0\ge 10^8/r = 1000/3 > 100$ and $4\pi^2|\delta|\le 4.738\cdot 10^7/q < T_0$; (H1) puts the zeros up to $T_0$ on the critical line. Also $T_0/(\pi|\delta|)\ge 10^8/(1.2\pi\cdot 10^6) = 1000/(12\pi)$, which is (4.86).
\item[(ii)] First line of err. $4.329\,e^{-0.1598\cdot 1000/3} = 3.18396\cdot 10^{-23}\le 3.184\cdot 10^{-23}$ and $0.802\,e^{-0.1065(1000/12\pi)^2} = 2.2915\cdot 10^{-33}\le 4.3166\cdot 10^{-33}$. With $qT_0 = 10^8$: $16.58280\cdot 3.184\cdot 10^{-23} = 5.27996\cdot 10^{-22}\le 5.28\cdot 10^{-22}$ and $16.58280\cdot 1.2\cdot 10^6\cdot 4.3166\cdot 10^{-33} = 8.5898\cdot 10^{-26}$, so the first line is at most $5.28\cdot 10^{-22} + 8.59\cdot 10^{-26}/q\le 5.281\cdot 10^{-22}$.
\item[(iii)] Coefficient of $x^{-1/2}$. $\sqrt{T_0} = 10^4/\sqrt{q}$ and $(2.337\cdot 18.42068 + 21.817)\cdot 10^4 = 648661.31$; also $2.85\log q + 74.38\le 110.33$. So $A\le 648662/\sqrt{q} + 111$.
\item[(iv)] Coefficient of $x^{-1}$. $3\log q + 17\le 54.835$ and $14|\delta|\le 1.68\cdot 10^7/q$, so the term is at most $55 + 1.7\cdot 10^7/q$.
\item[(v)] Coefficient of $x^{-3/2}$, correction (b). $\log q + 6\le 18.6116$, so
\begin{multline*}
(\log q+6)(1+6|\delta|)\le 18.6116 + \frac{6\cdot 1.2\cdot 10^6\cdot 18.6116}{q}\\ \le 18.6116 + \frac{1.3401\cdot 10^8}{q}\le 19 + \frac{1.35\cdot 10^8}{q}.
\end{multline*}
The printed $1+5|\delta|$ gives $18.6116 + 1.11670\cdot 10^8/q\le 19 + 1.2\cdot 10^8/q$, the line of p.~57.
\item[(vi)] Sum. $x^{-1}\le 10^{-4}x^{-1/2}$, $x^{-3/2}\le 10^{-8}x^{-1/2}$ and $1/q\le 1/\sqrt{q}$, so the last three terms of err are at most $x^{-1/2}$ times
\begin{multline*}
\frac{648662}{\sqrt q} + 111 + 0.0055 + \frac{1700}{q} + 1.9\cdot 10^{-7} + \frac{1.35}{q}\\ \le \frac{650363.35}{\sqrt q} + 111.0056 \le \frac{650400}{\sqrt q} + 112.
\end{multline*}
\end{enumerate}
With the printed $1.2\cdot 10^8$ the sum in (vi) is $650363.2/\sqrt q$. Correction (b) costs $0.15/\sqrt q$ of a margin of $36.8/\sqrt q$, and correction (a) costs nothing in (vi). Hence
\[
|E|\le 5.281\cdot 10^{-22} + \frac{1}{\sqrt x}\Bigl(\frac{650400}{\sqrt q} + 112\Bigr),
\]
the bound printed in Theorem~1.1 \cite[p.~3]{helfgottMajor}.

Apart from the change in step~(v), the displays of \S4.6 used for Theorem~1.1 are correct as printed. We note two numerical slips outside the proof of Theorem~1.1: in (4.52) \cite[p.~47]{helfgottMajor} the coefficient $5.053$ should be $5.056$, and in (4.72) \cite[p.~53]{helfgottMajor} the product is at most $0.32612\log x+0.33816$. We have not checked how they propagate.

\subsection{Proof of the main theorem}
We prove the main theorem of \S\ref{sec:statement}, conditional on (H1) and (H2).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $x\ge 10^8$, $\chi$ primitive mod $q\le 3\cdot 10^5$, $|\delta|\le 1.2\cdot 10^6/q$, and $T_0 = 10^8/q$.
\begin{enumerate}
\item By (H1) the zeros of $L(s,\chi)$ with $|\Im\rho|\le T_0$ lie on the critical line, and $T_0\ge\max(4\pi^2|\delta|,100)$ by (i).
\item The corrected Lemma~4.1 (\S\ref{sec:lemma41}) expresses $\Schi$ through the zeros, the residue $R$ and the contour error. The printed Lemma~4.1, as stated, is false for $\etaheart$; it is not used.
\item The contour error is at most $(\log q+6.01)(1+6|\delta|)x^{-1/2}$ by the norm bound of \S\ref{sec:prop46}. The residue satisfies $|R|\le 3\log q + 13.347|\delta| + 16.695 + \varepsilon_\chi\log x$ by Lemma~4.2, (PV) and the norms of $\etaheart$ (\S\ref{sec:prop46}; \cite[p.~43, (4.42)]{helfgottMajor}).
\item The zeros with $|\Im\rho|\le T_0$ contribute at most $(A-2)\sqrt x$, by the proof of Lemma~4.4 redone with (H2), as in the proof of Proposition~\ref{prop:46assembled}; those with $|\Im\rho|>T_0$ contribute at most $Bx$, by the bound of Lemma~4.5, proved with (H2), (3.3) and Theorem~15.1 of \cite{helfgottBook} as in the proof of Proposition~\ref{prop:46assembled} (\S\ref{subsec:inputs}; \cite[p.~10, (3.3)]{helfgottMajor}; \cite[p.~380, (15.1)]{helfgottBook}).
\item Proposition~\ref{prop:46assembled} combines these: $\varepsilon_\chi\log x\le 2\sqrt x$ uses up the two units, and (4.43) holds with $1+6|\delta|$.
\item Steps (ii) to (vi) of the previous subsection bound $\mathrm{err}_{\eta,\chi}(\delta,x)$ by $5.281\cdot 10^{-22} + (650400/\sqrt q + 112)/\sqrt x$.
\end{enumerate}
This is the conclusion of the main theorem.
\end{proof}
\section{Verification}\label{sec:verification}

The main theorem of \S\ref{sec:statement}, the counterexample of \S\ref{sec:lemma41},
the computation in Proposition~4.6 of \S\ref{sec:prop46} and the value of the weight
in \S\ref{sec:weight} are checked in Lean~4 with Mathlib. The code is in the repository
\url{https://github.com/sthubbar/lean-lab-preprints}, directory \url{HelfgottMajorArcs}, commit \texttt{a7fcce4}. The main theorem is also in
\url{https://github.com/sthubbar/goldbach-lean}, directory \url{entries/helfgottmajor}, commit \texttt{9efe987}, and is registered in the Palomar registry as \url{PALOMAR-2026-12-15-000064}.
All names below are in the namespace \texttt{LeanLab}.

\smallskip\noindent\emph{Main theorem.} Theorem~\ref{thm:main} is
\begin{center}
  \texttt{HelfgottMajor.SplitGaussian123.}\\
  \texttt{major\_arcs\_of\_book\_zero\_count : BookZeroCount} $\to$ \texttt{Theorem11}.
\end{center}
Here \texttt{BookZeroCount} is Hypothesis~(H2), the zero count
\cite[p.~86, (3.95)]{helfgottBook}, and \texttt{Theorem11} is the conclusion of
Theorem~\ref{thm:main} as an implication from \texttt{HelfgottInput}, which is
Hypothesis~(H1), the verification of Platt as quoted in \cite[\S1.2, p.~6]{helfgottMajor}.
Thus the Lean statement reads (H2) $\Rightarrow$ ((H1) $\Rightarrow$ Theorem~1.1), and both cited inputs enter as hypotheses of the theorem, not as axioms. The directory in \texttt{lean-lab-preprints}, including files the main theorem imports, also contains unproved statements, among them terms of the types of (H1) and (H2) and statements of Theorem~1.1 with and without (H1) (\texttt{GRHComputations.\allowbreak platt}, \texttt{HelfgottArcs.\allowbreak helfgottInput}, \texttt{HelfgottMajor.\allowbreak ZeroCount1623.\allowbreak book\_zero\_count}, \texttt{HelfgottArcs.\allowbreak major\_1\_1}, \texttt{HelfgottArcs.\allowbreak major\_1\_1'}); the main theorem uses none of them, as its list of axioms shows. The theorem
depends on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}
only, the standard ones of Lean and Mathlib; every other step, including the
inequalities \cite[p.~36, (4.20)]{helfgottMajor} and \cite[p.~67, (A.33)]{helfgottMajor} and the case of \cite[p.~380, Thm.~15.1]{helfgottBook} that we use (\texttt{SplitGaussian123.\allowbreak book\_mellin\_opposite\_sign\_closed\_strip}), is proved. The transform
$\hatetaheart$ is the one sided transform of \S\ref{sec:weight}.

\smallskip\noindent\emph{Lemma 4.1.} Theorem~\ref{thm:41false} is
\texttt{HelfgottMajor.\allowbreak printed\_gaussian\_lemma\_4\_1\_false}, the negation of the printed
Lemma~4.1 for $\etaheart$ and $x\ge1$, refuted at $q=5$, $\chi$ the even quadratic
character, $x=256$, $\delta=0$; the formal statement splits the sum over zeros at height
$T=100$, which does not affect the comparison. Its proof uses
Lemma~\ref{lem:41corrected}, which is
\texttt{HelfgottMajor.\allowbreak Lemma41Frontier1122.\allowbreak lemma\_4\_1\_gaussian\_corrected\_frontier},
stated with the sum over zeros split in the same way at any height $T\ge\max(4\pi^2|\delta|,100)$, and with $c$ an unspecified constant bounded as in Lemma~\ref{lem:41corrected}, present for every $\chi$.
Corollary~\ref{cor:41bound}, with its hypothesis on the zeros replaced by the stronger one of
Proposition~4.6 (all non-trivial zeros with $|\Im\rho|\le T$ on the critical line, where
$T\ge\max(4\pi^2|\delta|,100)$), is
\texttt{HelfgottMajor.\allowbreak S16MainFrontier.\allowbreak explicit\_formula\_remainder\_corrected\_frontier\_S16}.
All three depend on the standard axioms only. The bound for the zeros up to $T_0$ in the
proof of Proposition~\ref{prop:46assembled} is
\texttt{HelfgottMajor.\allowbreak MainBook123.\allowbreak low\_zero\_bound\_slack\_of\_book}.
The bound for the zeros above $T_0$, with the boundary term of (4.27) kept, with $\rho$ paired with $1-\bar\rho$ in place of $1-\rho$, and through (3.3) and \cite[p.~380, (15.1)]{helfgottBook} as in the proof of Proposition~\ref{prop:46assembled}, is
\texttt{HelfgottMajor.\allowbreak SplitGaussian123.\allowbreak tail\_mass\_of\_book\_zero\_count}.

\smallskip\noindent\emph{Proposition 4.6.} In \texttt{HelfgottMajor.Lemma41Terms}:
\texttt{printed\_fails} (the first part of Lemma~\ref{lem:46fails}, with the closed forms of (4.42)), \texttt{printed\_is\_swap}
($|\etaheart|_2\le 0.942$ and $2\pi|\etaheart'|_2\le 4.183$), \texttt{repaired}
(the second part of Lemma~\ref{lem:46fails}), \texttt{repaired\_R} (the
closing inequality of p.~44 with $1+6|\delta|$), \texttt{sec46\_repaired} (the bound of
step (v)) and \texttt{thm11\_survives} (the final inequality of step (vi)).

\smallskip\noindent\emph{The weight.} \texttt{HelfgottArcs.remark\_fails\_at\_zero} states
$\hatetaheart(0)\ne\sqrt{2\pi}$, from \texttt{HelfgottArcs.fhat\_etaHeart\_zero}, which
gives $\hatetaheart(0)=\sqrt{2\pi}/2$. This is the case $\delta=0$ of
Lemma~\ref{lem:hatheart}.

\smallskip\noindent\emph{Checked by hand.} Lemma~\ref{lem:zc-compare} and the rest of \S\ref{sec:zerocount}, Lemma~\ref{lem:hatheart} for $\delta\ne 0$, and the two numerical slips noted in \S\ref{sec:assembly} are proved or computed by hand, with the decimals recomputed numerically. Hypotheses (H1) and (H2) are cited.

\smallskip\noindent\emph{Data availability.} The code is public at the two addresses and commits above. The command \texttt{lake build}, run in the directory \url{HelfgottMajorArcs}, checks every theorem named in this section.

\section*{Acknowledgement of tools}

Steve Hubbard designed the research program and directed this work. AI tools, chiefly
Claude, with code also from Codex, DeepSeek, Gemini and Mistral, were used to write the Lean code, and Claude drafted the text. The
author takes full responsibility for the content.

\end{document}